\documentclass[12pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}
\usepackage{multicol, comment}
\usepackage{pictexwd, dcpic}
\usepackage{fancyhdr}
\usepackage{mathrsfs}
\usepackage{latexsym,mathtools}
\usepackage{bm, enumerate}
\usepackage{graphicx}
\usepackage{color,soul}
\usepackage{xcolor}
\usepackage{dsfont}
\usepackage{todonotes}
\usepackage{tikz-cd}

\makeatletter
\@namedef{subjclassname@2020}{%
	\textup{2020} Mathematics Subject Classification}
\makeatother

\newcommand{\beq}{\begin{eqnarray}}
	\newcommand{\eeq}{\end{eqnarray}}
\newcommand{\beqn}{\begin{eqnarray*}}
	\newcommand{\eeqn}{\end{eqnarray*}}

\reversemarginpar

\numberwithin{equation}{section}

\newtheorem{theorem}{\bf Theorem}[section]
\newtheorem{lemma}[theorem]{\bf Lemma}

\theoremstyle{remark}
\newtheorem{definition}[theorem]{\bf Definition}

\newtheorem{Non-example}[theorem]{\bf Non-Example}
\newtheorem{remark}[theorem]{\bf Remark}

\theoremstyle{definition}

\theoremstyle{remark}

\hypersetup{
	colorlinks,
	citecolor=blue,
	linkcolor=black,
	urlcolor=blue}

\usepackage[bibencoding=utf8,style=alphabetic,backend=biber]{biblatex}

\bibliography{references}
\begin{document}

\title[Jordan-H\"older Components]{Holomorphic Self-Maps of the Spectral Polyball and Polydisc: A Jordan--H\"older Perspective}

\author[H. Dhilawala]{Hasan Dhilawala}
\address{Department of Mathematics, Indian Institute of Science Education and Research, Dr.\ Homi Bhabha Road, Pashan, Pune, Maharashtra 411008, India.}

\subjclass[2020]{Primary 32H02, 47A13; Secondary 47A56, 32A07, 46L52, 15A18}
\keywords{Spectral polyball, spectral polydisc, holomorphic self-maps, Jordan--H\"older components, Taylor joint spectrum, Cartan's theorem}

\date{\today}

\maketitle

\begin{abstract}
We establish multivariable analogues of the results of Ransford and White on holomorphic self-maps of the spectral unit ball. Working in a dimension-fixed setting of tuples of complex matrices of a fixed size, we study holomorphic self-maps of the spectral polyball and the spectral polydisc. We prove that every holomorphic self-map of either the spectral polyball or the spectral polydisc preserves the equivalence of Jordan--H\"older components of matrix tuples. Furthermore, we obtain an analogue of Cartan's theorem on the spectral polyball: any holomorphic self-map that fixes the zero tuple and has the identity as its derivative at the origin must preserve the Jordan--H\"older components of every tuple in the domain and fix every scalar tuple in the open Euclidean unit ball. In particular, since the set of joint eigenvalues---the Taylor joint spectrum---is a special case of the Jordan--H\"older components when the matrix tuple is commuting, we obtain Taylor joint spectrum analogues of the Ransford--White results as a consequence.
\end{abstract}


\section{Introduction}

Throughout this paper, $d \ge 1$ denotes the length of a matrix tuple, $N \ge 1$ denotes the matrix size, and $\mathbb{M}_N^d$ denotes the space of all $d$-tuples of $N \times N$ complex matrices (with $\mathbb{M}_N = \mathbb{M}_N^1$). For $d = 1$, let $\mathbb{B}_N^1 = \{X \in \mathbb{M}_N : \Vert{}X\Vert{} < 1\}$ be the open operator-norm unit ball, and consider the \textbf{spectral unit ball}
\[\widetilde{\mathbb{B}}_N^1 = \{S^{-1}XS : X \in \mathbb{B}_N^1,\ S \in GL_N(\mathbb{C})\},\]
which consists of all $N \times N$ matrices with spectral radius strictly less than $1$. In~\cite{ransford1991holomorphic}, Ransford and White initiated the study of holomorphic self-maps of $\widetilde{\mathbb{B}}_N^1$. Because $\widetilde{\mathbb{B}}_N^1$ contains unbounded similarity orbits (such as arbitrary nilpotent matrices), classical rigidity theorems fail at the matrix level; nevertheless, Ransford and White showed that rigidity persists at the level of spectra, establishing the following two foundational results.

\begin{theorem}\cite{ransford1991holomorphic}\label{1.1}
    Let $F:\widetilde{\mathbb{B}}^1_N\to\widetilde{\mathbb{B}}^1_N$ be a holomorphic map. If $A,B \in \widetilde{\mathbb{B}}^1_N$ and $\sigma(A)=\sigma(B)$, then $\sigma(F(A))=\sigma(F(B))$.
\end{theorem}

\begin{theorem}\cite{ransford1991holomorphic}\label{1.2}
    Let $F: \widetilde{\mathbb{B}}_N^1 \to \widetilde{\mathbb{B}}_N^1$ be a holomorphic map such that $F(0)=0$ and $F'(0)=I$. Then:
    \begin{enumerate}
        \item $\sigma(F(X))=\sigma(X)$ for every $X \in \widetilde{\mathbb{B}}_N^1$;
        \item $F(\lambda I)= \lambda I$ for every $\lambda\in\mathbb{C}$.
    \end{enumerate}
\end{theorem}

Our primary motivation is to obtain multivariable analogues of Theorems~\ref{1.1} and~\ref{1.2}. In the multivariable setting, there are several competing notions of joint spectrum, with the Taylor joint spectrum \cite{TAYLOR1970172} being the most prevalent because of its rich functional calculus. However, the Taylor joint spectrum is defined only for commuting tuples. Consequently, obtaining a Taylor joint spectrum analogue of Theorem~\ref{1.1} would require assuming that the holomorphic map $F$ sends commuting matrix tuples to commuting matrix tuples, which imposes a very stringent condition on $F$. It is therefore necessary to use a notion of joint spectrum that does not assume commutativity and subsumes the Taylor joint spectrum when the underlying tuple is commuting. To this end, we work with the Jordan--H\"older components of a tuple $A = (A_1, \dots, A_d) \in \mathbb{M}_N^d$ (viewing $\mathbb{C}^N$ as a module over the free algebra $\mathbb{C}\langle z_1, \dots, z_d \rangle$ via $A$), denoting the multiset of Jordan--H\"older components of $A$ by $\sigma_{JH}(A)$, and writing $\sigma_{JH}(A) \sim \sigma_{JH}(B)$ when $A$ and $B$ have equivalent Jordan--H\"older components counted with multiplicity.

In our dimension-fixed setting, holomorphicity is defined in the usual complex-analytic sense without any additional algebraic invariance assumptions:

\begin{definition}[Holomorphic function]
    Let $E \subseteq \mathbb{M}_N^d$ be an open set. A function $F : E \to \mathbb{M}_N^d$ is said to be \emph{holomorphic} if for every $X \in E$ and every $H \in \mathbb{M}_N^d$,
    \begin{equation*}
        \lim_{\mathbb{C} \ni z \to 0} \frac{F(X + zH) - F(X)}{z} \quad \text{exists}.
    \end{equation*}
\end{definition}

To state our main results, let $\mathbb{B}_N^d = \{X = (X_1, \dots, X_d) \in \mathbb{M}_N^d : \Vert{}X_1 X_1^* + \dots + X_d X_d^*\Vert{} < 1\}$ be the open unit row ball or the set of strict row contractions, and define the \textbf{spectral polyball} $\widetilde{\mathbb{B}}_N^d$ by
\begin{equation}
    \widetilde{\mathbb{B}}_N^d = \{S^{-1}XS = (S^{-1}X_1S, \dots, S^{-1}X_dS) : X \in \mathbb{B}_N^d,\ S \in GL_N(\mathbb{C})\}.
\end{equation}
Our first main result extends Theorem~\ref{1.1} to $\widetilde{\mathbb{B}}_N^d$.

\begin{theorem}\label{Result1}
    Let $F:\widetilde{\mathbb{B}}^d_N\to\widetilde{\mathbb{B}}^d_N$ be a holomorphic map. If $A,B \in \widetilde{\mathbb{B}}^d_N$ and $\sigma_{JH}(A) \sim \sigma_{JH}(B)$, then $\sigma_{JH}(F(A)) \sim \sigma_{JH}(F(B))$.
\end{theorem}

Next, let $\mathbb{D}_N^d = \{X = (X_1, \dots, X_d) \in \mathbb{M}_N^d : \Vert{}X_j\Vert{} < 1 \text{ for } 1 \le j \le d\}$ be the open unit polydisc, and define the \textbf{spectral polydisc} $\widetilde{\mathbb{D}}_N^d$ by
\begin{equation}
    \widetilde{\mathbb{D}}_N^d = \{S^{-1}XS = (S^{-1}X_1S, \dots, S^{-1}X_dS) : X \in \mathbb{D}_N^d,\ S \in GL_N(\mathbb{C})\}.
\end{equation}
Our second main result establishes the corresponding preservation property on $\widetilde{\mathbb{D}}_N^d$.

\begin{theorem}\label{Result2}
    Let $F:\widetilde{\mathbb{D}}_N^d\to\widetilde{\mathbb{D}}_N^d$ be a holomorphic map. If $A,B \in \widetilde{\mathbb{D}}_N^d$ and $\sigma_{JH}(A) \sim \sigma_{JH}(B)$, then $\sigma_{JH}(F(A)) \sim \sigma_{JH}(F(B))$.
\end{theorem}

We also obtain an analogue of Cartan's theorem (Theorem~\ref{1.2}) on the spectral polyball, where for $\lambda = (\lambda_1, \dots, \lambda_d) \in \mathbb{B}_1^d$ we write $\lambda I = (\lambda_1 I, \dots, \lambda_d I)$.

\begin{theorem}\label{Introcartan1}
    Let $G:\widetilde{\mathbb{B}}_N^d \to \widetilde{\mathbb{B}}_N^d$ be an analytic map such that $G(0)=0$ and $G'(0)=I$. Then:
    \begin{enumerate}
        \item $\sigma_{JH}(G(X)) \sim \sigma_{JH}(X)$ for every $X \in \widetilde{\mathbb{B}}_N^d$;
        \item $G(\lambda I) = \lambda I$ for every $\lambda \in \mathbb{B}^d_1 $.
    \end{enumerate}
\end{theorem}

We remark that we have not been able to establish an analogue of Theorem~\ref{Introcartan1} for the spectral polydisc $\widetilde{\mathbb{D}}_N^d$.

Finally, we gratefully acknowledge the influence of the paper\cite{salomon2020algebras} by Salomon, Shalit, and Shamovich, which motivated much of our approach. In that paper, the authors studied algebras of bounded noncommutative (nc) functions on subvarieties of the noncommutative unit ball (as well as its similarity envelope) and solved the bounded and completely bounded isomorphism problems using nc spectral radius. Our setting differs fundamentally from theirs: ~\cite{salomon2020algebras} consider graded nc functions defined simultaneously across all matrix levels $N \ge 1$---which by definition must respect direct sums and joint similarities ($S^{-1}F(X)S = F(S^{-1}XS)$)\cite{agler2020operator}\cite{kaliuzhnyiverbovetskyi2014foundationsfreenoncommutativefunction}.By contrast, our matrix dimension $N$ is fixed and we do not assume any similarity-preserving property on our holomorphic maps. Despite this weaker hypothesis, our proofs proceed largely along the lines of~\cite{salomon2020algebras}; the key ingredient bridging our dimension-fixed setting to theirs is the following module-theoretic characterization of Jordan--H\"older equivalence via traces of arbitrary words acting on the tuple.
\begin{theorem}\label{problemlemma}
     Let $A = (A_1,...,A_d)$ and $B = (B_1,...,B_d)$ be matrix tuples such that:
    \begin{equation*}
    \mathrm{Tr}(w(A)) = \mathrm{Tr}(w(B)) \quad \text{for all words } w, \iff \         
     \sigma_{JH}(A) \sim \sigma_{JH}(B).
     \end{equation*}
     
\end{theorem}

\section{Jordan Holder components}
We say that a matrix tuple is \textit{irreducible} if it does not have a joint invariant subspace. Given a matrix tuple $X$, by the Jordan--Holder Theorem \cite{lang2005algebra}, there is an invertible matrix $S$ such that \begin{equation}\label{JH_Triangle}
    S^{-1}XS = \begin{bmatrix}
X^{(1)} & & * \\
        & \ddots & \\
0       & & X^{(k)}
\end{bmatrix}
\end{equation}
where each $X^{(j)}$ is irreducible. Moreover, the integer $k$ is unique and is called the length of $X$. Furthermore, if $X$ has two such decompositions 
 \[
\begin{bmatrix}
Y^{(1)} & & * \\
        & \ddots & \\
0       & & Y^{(k)}
\end{bmatrix}
\quad \text{and} \quad
\begin{bmatrix}
Z^{(1)} & & * \\
        & \ddots & \\
0       & & Z^{(k)}
\end{bmatrix}
\]
where each $Y^{(j)}$ and $Z^{(l)}$ are irreducible, then there exists a permutation $\gamma$ of $\{1,...,k\}$ such that $Y^{(i)}$ is similar to $ Z^{\gamma(i)}$ for all $1\leq i \leq k $. Note that the length of any irreducible tuple $X$ is one.
\begin{definition}
Let $X$ be a matrix tuple and \eqref{JH_Triangle} be its Jordan--Holder upper triangularization. The set 
$$
\sigma_{JH}(X)=\{X^{(1)},...,X^{(k)}\}
$$ is referred to as the set of Jordan--Holder components. 
\end{definition}
The Jordan–Hölder theorem establishes that the simple composition factors (and their multiplicities) of a finite-length module are invariant up to isomorphism \cite{lang2005algebra}. In representation theory, where finite-dimensional representations are viewed as modules over an algebra, these composition factors correspond to the irreducible constituents of a representation \cite{etingof2011introduction}, and the existence of a composition series translates in matrix theory to simultaneous block-triangularization into irreducible diagonal blocks.

It is a classical result that every commuting matrix tuple $X$ can be simultaneously triangularized with the diagonal entries constituting the set of Joint eigenvalues:
$$
\sigma_p(X)=\{\lambda\in \mathbb{C}^d: X_jv=\lambda_jv \mbox{ for some }v\neq 0\}.
$$It is also well-known that for matrices, the set of joint eigenvalues coincides with the Taylor joint spectrum. Thus for a commuting matrix tuple $X$, $\sigma_{JH}(X)=\sigma_p(X).$

We now recall a result from general module theory. 

\begin{lemma}[Corollary 3.8,\cite{lang2005algebra}]\label{corollary}
    Let $K$ be a field and $R$ be a $K$-algebra, and let $E,\ F$ be semisimple $R$-modules, finite dimensional over $K$. For each $\alpha\in R$, let $\alpha_E, \ \alpha_F$ be the corresponding $K$-endomorphisms on $E$ and $F$ respectively. Suppose that the traces are equal; that is,
    $\text{Tr}(\alpha_E)=\text{Tr}(\alpha_F) \ \text{for all } \alpha\in R.$ Then $E$ is isomorphic to $F$ as $R$-module.
\end{lemma}

We say a module $V$ is \textit{simple} if the only submodules of $V$ are $ 0$ and itself. For any module $V$, a \emph{composition series} is a finite chain of submodules:
    \[
    0 = V_0 \subset V_1 \subset V_2 \subset \dots \subset V_k = V
    \]
    such that each quotient $S_j := V_j / V_{j-1}$ is a simple (irreducible) $R$-module for $j = 1, \dots, k$.
    The Jordan-H\"older Theorem \cite{lang2005algebra} asserts that the multiset of isomorphism classes of simple quotients $\{ [S_1], \dots, [S_k] \}$, together with their multiplicities, is uniquely determined by $V$, independent of the choice of composition series.
    The \emph{semisimplification} of $V$, denoted $V^{\mathrm{ss}}$, is the semisimple $R$-module defined by:
    \begin{equation*}
        V^{\mathrm{ss}} := \bigoplus_{j=1}^k S_j \cong \bigoplus_{[S]} S^{\oplus m_V(S)},
    \end{equation*}
    where $[S]$ ranges over all isomorphism classes of simple finite-dimensional $R$-modules, and $m_V(S) \ge 0$ is the multiplicity of $S$ in any composition series of $V$. 

\begin{theorem}\label{problemlemma}
     Let A = ($A_1,...,A_d$) and B = ($B_1,...,B_d$) be matrix tuples such that:
    \begin{equation*}
    \mathrm{Tr}(w(A)) = \mathrm{Tr}(w(B)) \quad \text{for all words } w \iff \         
     \sigma_{JH}(A) \sim \sigma_{JH}(B).
     \end{equation*}
\end{theorem}

\begin{proof}
    We define $R =\mathbb{C}\langle X_1,...,X_d\rangle $ be the free associative algebra on d-generators over $\mathbb{C}$. The elements of $R$ are formal linear combinations of words, $w \in \mathbb{F}^d$:
    \begin{equation*}
        r = \sum_{w\in\mathbb{F}^d}c_ww , \ \ c_w\in\mathbb{C},\ \ \text{with finitely many} \ c_w \neq 0
    \end{equation*}
    Now given a tuple $A=(A_1,...,A_d)\in \mathbb{M}_N^d$ we define an algebra homomorphism $\rho_A:R\to\mathbb{M}_N$ by mapping $X_i\to A_i$. This turns the vector space $V_A=\mathbb{C}^N$ into a left R-module of dimension $N$.

    Take $A^{ss}$ to be the block diagonal part of $A$ after simultaneous upper triangularization. We know $V_{A^{ss}}^{ss}= V_{A^{ss}}$ since it is already a sum of simple modules.

    \noindent Given that Tr($\rho_A(r)$) = Tr($\rho_B(r)$), by Corollary \ref{corollary}, we have $V_A^{ss}\cong V_B^{ss}$. Similarly, $V_A^{ss}\cong V_{A^{ss}}$ and therefore, $V_{A^{ss}}\cong V_{B^{ss}} $. 
    
    Now we know two R-modules $V_1 \ \&\ V_2$ are isomorphic (R is a ring, $\rho_1,\rho_2$ are the actions of R on each of them) iff there exists a linear bijection $T:V_1\to V_2$ such that: 
    $$
    T\rho_1(a)=\rho_2(a)T \ \text{ for every}\  a\in R.
    $$
    
    Since the modules $V_A\ \& \ V_B$ are in $\mathbb{C}^N$ the corresponding bijection $T$ is an invertible matrix. From this we get, $A^{ss}\sim B^{ss}. $
    
    \noindent The converse is also true and straightforward to prove.
\end{proof}

\begin{remark}
    Given $A,B\in \mathbb{M}_n^d$, $\sigma_{JH}(A)\sim\sigma_{JH}(B)\implies\sigma(A_i)=\sigma(B_i) \ \text{for all}  \ 1\leq i\leq d.$ Since individual spectrum is completely characterized if Tr($A_i^k$)$=$Tr($B_i^k$) for every $k\in\mathbb{N}$.
\end{remark}

\section{Holomorphic maps preserve Jordan--H\"older components}

In \cite{salomon2020algebras}, Salomon, Shalit, and Shamovich study the spectral polyball $\widetilde{\mathbb{B}}_N^d$. They define a \textit{spectral radius} $\rho_B$ for the polyball which is consistent with the spectral radius $\rho$ of a single matrix in terms of its dependence on its invariant subspaces. We use properties of the domain to show that holomorphic maps preserve Jordan-H\"older components.

For the spectral polyball $\widetilde{\mathbb{D}}^d_N$, the spectral radius $\rho_D$ is consistent with the conventionally defined \textit{joint spectral radius}.\cite{ROTA1960379}\cite{cicone2015notejointspectralradius}\cite{WIRTH200217} We show that some of the same properties hold for this domain and that holomorphic maps on these domains also preserve Jordan-H\"older components. 

\subsection{Spectral Polyball}

The polyball $\mathbb{B}_N^d $ is defined as:
\begin{equation}
    \mathbb{B}_N^d= 
    \{X\in \mathbb{M}_N^d : \lvert\lvert\sum_{i=1}^d X_iX_i^* \rvert\rvert < 1\}
\end{equation}
The \textit{spectral polyball} $\widetilde{\mathbb{B}}_N^d$ is then defined
\begin{equation}
    \widetilde{\mathbb{B}}_N^d= \{S^{-1}XS=(S^{-1}X_1S,...,S^{-1}X_dS): X\in\mathbb{B}_N^d, S\in GL_N(\mathbb{C})\}
\end{equation}
For every $X \in \mathbb{M}_N^d$ we have the associated completely positive map given by
\begin{equation*}
    \Psi_X(T)=\sum_{i=1}^{d}X_iTX_i^*.
\end{equation*}
A point $X$ is in $\mathbb{B}^d_N$ if and only if $\Psi_X(I)<I$. If $\Psi_X(I)=I$ then $X$ is a \emph{coisometry}.

We define a spectral radius for these matrices. Given $k \in \mathbb{N}$, let $w$ denote a monomial or word
of degree k in the entries of X . We define the \textit{spectral radius $\rho_B$} to be 
\begin{equation}
    \rho_{B}(X)=\lim_{k\to\infty}\lvert\lvert \sum_{\lvert w\rvert=k}w(X)w(X)^*\rvert\rvert^{1/2k}=\lim_{k\to\infty}\lvert\lvert \Psi_X^k(I)\rvert\rvert^{1/2k}.
\end{equation}
\begin{lemma}[Lemma 4.4,\cite{salomon2020algebras}]\label{4.4}
    For every $X \in \mathbb{M}_N^d$ we have that:
    \\ (1) for every $S\in GL_N$, $\rho_B(X)=\rho_B(S^{-1}XS)$
    \\ (2) if X is irreducible, then $\rho_B(X)=\min\{\lvert\lvert S^{-1}XS\rvert\rvert, S \in GL_N$\}
    \\ (3) if X is reducible and if $X_1,...,X_k$ gives the joint spectrum, then 
    $$
    \rho_B(X)=\max\{\rho_B(X_1),...,\rho_B(X_k)\}.
    $$ 
\end{lemma}

\begin{lemma}[Lemma 4.5,\cite{salomon2020algebras}]\label{4.5}
    Let $X \in \mathbb{M}_N^d$ and $k \in \mathbb{N}$. Then $\rho_B(X)<1$ if and only if $\lim_{k \to \infty} \lvert\lvert X^{(k)}\rvert\rvert = 0$, and this happens if and only if $X \in \widetilde{\mathbb{B}}^d$
\end{lemma}
Note that Lemma \ref{4.5} gives a quantitative criterion for a membership in the spectral polyball. We now show that Jordan-H\"older components are preserved.
\begin{theorem}\label{Result1}
    Let $F:\widetilde{\mathbb{B}}^d_N\to\widetilde{\mathbb{B}}^d_N$ be a holomorphic map. If A,B $\in \widetilde{\mathbb{B}}^d_N$ and $\sigma_{JH}(A)\sim\sigma_{JH}(B)$ then $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(B))$.
\end{theorem}
\begin{proof}
    For any $X \in \widetilde{\mathbb{B}}^d_N$, there exists $ Y \in \mathbb{B}^d_N$ such that $X$ is similar to $Y$. We note that for each $i=1,2,\dots, d$,
    \begin{equation*}
        Y_iY_i^*\leq\sum_{i=1}^d Y_iY_i^* = \Psi_Y(I) <I. 
    \end{equation*}
    A standard computation then yields that $\lvert \mathrm{Tr}(Y_i)\rvert<N$ and since $X$ is similar to $Y$, $\lvert \mathrm{Tr}(X_i)\rvert<N$.
    It follows by an iterative argument that for every $k\geq 1$,
    $$
    \Psi_{Y}^k(I)<I.
    $$Thus for any word $w$ of length $k$,
    \begin{equation*}
        w(Y)w(Y)^*\leq\sum_{\lvert \alpha \rvert=k}\alpha (Y)\alpha (Y)^* = \Psi_{Y}^k(I) < I.
    \end{equation*}
    As above, this gives $\lvert \mathrm{Tr}(w(Y))\rvert < N$ for every word $w$. Since $X$ is similar to $Y$, the same holds for $X$ as well. Thus we have proved that whenever $X\in \widetilde{\mathbb B}^d_N$, 
    \begin{equation}\label{ToBeUsed}
    \lvert \mathrm{Tr}(w(X))\rvert < N
    \end{equation}holds for every word $w$ of finite length. We now proved the assertion in two cases, where we use this observation crucially.
\medskip
    
 \noindent   \textbf{Case 1 :  $A$ is an irreducible tuple.} In this case $\sigma_{JH}(A)$ has only one Jordan-Hölder component and so $\sigma_{JH}(A)\sim A$. Therefore $A \sim B$.
    There exists $C \in GL_N$ such that:
    \begin{equation*}
        e^{-C}Ae^C = B
    \end{equation*}
    For any word $w$, we can define a holomorphic function $g_w : \mathbb{C} \to \mathbb{C}$:
    \begin{equation*}
        g_w(z)= \mathrm{Tr}(w(F(e^{-zC}Ae^{zC})))
    \end{equation*}
     Now since $g_w$ is a bounded entire function, by Liouville's theorem, $\mathrm{Tr}(F(w(A)))=\mathrm{Tr}(F(w(B))) \ \forall \ w.  $
     By Theorem \ref{problemlemma}, $\sigma_{JH}(F(A)) \sim \sigma_{JH}(F(B))$.
\medskip

\noindent \textbf{Case 2 : A is reducible}. Let $A^{ss} + U$ denote the block upper triangular representation of A, where U is a strictly upper triangular block matrix and so, there exists $D \in GL_N$ such that
     \begin{equation*}
        e^{-D}(A^{ss} +U)e^D = A.
    \end{equation*}
    Here we take $g_w : \mathbb{C} \to \mathbb{C}$ to be
    \begin{equation*}
        g_w(z)= \mathrm{Tr}(w(F(e^{-zD}(A^{ss}+zU)e^{zD}))).
    \end{equation*}
    From Lemma \ref{4.4} (3) we can show that $\rho(A^{ss})=\rho(A^{ss} + T)<1$ for any block upper triangular matrix tuple $T$ and by Lemma \ref{4.5} $A^{ss}+T\in\widetilde{\mathbb{B}}^d_N$.
    \\Now since $g_w$ is a bounded entire function,  Tr$(w(F(A)))=$Tr$(w(F(A^{ss}))) \ \forall \ w$. Therefore $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(A^{ss}))$.
    Similarly, $\sigma_{JH}(F(B))\sim\sigma_{JH}(F(B^{ss}))$.
    \\$\sigma_{JH}(A) \sim \sigma_{JH}(B) \implies \sigma_{JH}(A^{ss}) \sim \sigma_{JH}(B^{ss})$ and since these are block diagonal matrices $A^{ss} \sim B^{ss}$. Following arguments in case 1 we get $\sigma_{JH}(F(A^{ss}))\sim\sigma_{JH}(F(B^{ss}))$.    
\end{proof}

\subsection{Spectral Polydisc}
The polydisc $\mathbb{D}_N^d$ is defined as:
\begin{equation}
    \mathbb{D}_N^d=\{X\in\mathbb{M}_N^d:\max\limits_{1\leq j\leq d}\lvert\lvert X_i \rvert\rvert < 1\}
\end{equation}
The \textit{spectral polydisc} $\widetilde{\mathbb{D}}_N^d$ is then defined
\begin{equation}
    \widetilde{\mathbb{D}}_N^d= \{S^{-1}XS=(S^{-1}X_1S,...,S^{-1}X_dS): X\in\mathbb{D}_N^d, S\in GL_N(\mathbb{C})\}
\end{equation}
A point X is in $\mathbb{D}^d_N$ if and only if $\Psi_{X_i}(I)<I$ for $1\leq i\leq d$.
\begin{lemma}\label{polydisclemma}
    Suppose that $X\in\mathbb{M}^d_N$ and $Y\in\mathbb{M}^d_M$ are similar to points in $\mathbb{D}_N^d$ and $\mathbb{D}^d_M$, respectively. Then, for every d-tuple of $N\times M$ matrices $Z$, the matrix tuple 
    \begin{equation*}
        \begin{bmatrix}
        X &Z\\
        0 &Y 
        \end{bmatrix}\in\widetilde{\mathbb{D}}^d_{N+M} .
    \end{equation*}
\end{lemma}
\begin{proof}
    Let, $S^{-1}XS\in\mathbb{D}^d_N$ and $T^{-1}YT\in\mathbb{D}^d_M$, where $S,T$ are invertible matrices. Let $t>0$ and consider conjugation by $tS\oplus t^{-1}T$
    \begin{equation}\label{matrix}
        \begin{bmatrix}
            tS^{-1} & 0\\
            0 & t^{-1}T
        \end{bmatrix}
        \begin{bmatrix}
            X & Z\\
            0 & Y
        \end{bmatrix}
        \begin{bmatrix}
            t^{-1}S & 0\\
            0 & tT
        \end{bmatrix}
        = 
        \begin{bmatrix}
            S^{-1}XS & t^{2}S^{-1}ZT\\
            0 & T^{-1}YT
        \end{bmatrix} = A(t)
    \end{equation}
    We note that $S^{-1}XS\oplus T^{-1}YT \in \mathbb{D}^d_{M+N}$. So, $\lim_{t\to 0} A(t) \in \mathbb{D}^d_{N+M}$ and since $\mathbb{D}^d_{N+M}$ is open, there exists $t>0$ such that $A(t)\in \mathbb{D}^d_{N+M}$.
\end{proof}
 Given $k \in \mathbb{N}$, let $w$ denote a monomial or word
of degree $k$ in the entries of $X$ . We define the \textit{spectral radius} $\rho_D$ as:
\begin{equation}
    \rho_D(X)=\lim_{k\to\infty}\Bigg(\sup_{\lvert w\rvert=k}\lVert w(X)\rVert^{1\over k}\Bigg)
\end{equation}
Rota first introduced this definition of joint spectral radius \cite{ROTA1960379}. It has been well studied, and we present the following result.

\begin{lemma}\cite{cicone2015notejointspectralradius}\label{spectralproperty}
    For every $X \in \mathbb{M}_N^d$ we have that:
    \\ (1) for every $S\in GL_N$, $\rho_D(X)=\rho_D(S^{-1}XS)$
    \\ (2) if X is reducible and if $X_1,...,X_k$ gives the joint spectrum, then 
    $$\rho_D(X)=\max\{\rho_D(X_1),...,\rho_D(X_k)\}$$
\end{lemma}

\begin{lemma}\label{equivalence}
    Let $X\in\mathbb{M}_n^d$, if $X\in\widetilde{\mathbb{D}}^d_N$ then $\rho_D(X)<1$
\end{lemma}
\begin{proof}
    For $X\in\widetilde{\mathbb{D}}^d_N$, we can assume without loss of generality, $X\in\mathbb{D}^d_N$ by Lemma \ref{spectralproperty} (1). Now $\lVert X_i\rVert<r<1$ for each $1\leq i \leq d$. For any $w$ of length $k$,
    \begin{align*}
        w(X)&=\lVert X_{i_1}...X_{i_k}\rVert
        \\&\leq\lVert X_{i_1}\rVert...\lVert X_{i_k}\rVert<r^k
    \end{align*}
    From this we get,
    \begin{equation*}
        \lim_{k\to\infty}\Bigg(\sup_{\lvert w\rvert=k}\lVert w(X)\rVert\Bigg)^{1/k}<r<1.
    \end{equation*}
    Therefore, $\rho_D(X)<1$.
\end{proof}

\begin{remark}
    The spectral polydisc $\widetilde{\mathbb{D}}^d_N$ is not the same as cartesian product of spectral unit disc $\widetilde{D}^d_N$ and we illustrate that in the case d=2:
    \begin{equation}
        X_1=\begin{bmatrix}
            3/4 &1\\
            0& 0
        \end{bmatrix},X_2=\begin{bmatrix}
            3/4& 0\\
            1& 0
        \end{bmatrix}
    \end{equation}
    Now, $X_1$ and $X_2$ are in the unit spectral disc since $\rho(X_1)=\rho(X_2)=3/4$. However, the spectral radius of the product $X_1X_2$ is $25/16$.
    Take the polynomial of the form $(X_1X_2)^k$, then
    \begin{equation*}
        \lim_{k\to\infty}\lVert (X_1 X_2)^k\rVert^{1/2k}=5/4\leq\rho_D(X_1,X_2).
    \end{equation*}
    By Lemma \ref{equivalence}, $X=(X_1,X_2)$ is not in the spectral polydisc $\widetilde{\mathbb{D}}^d_N$.
\end{remark}

\begin{theorem}\label{Result2}
    Let $F:\widetilde{\mathbb{D}}_N^d\to\widetilde{\mathbb{D}}_N^d$ be a holomorphic map. If A,B $\in \widetilde{\mathbb{D}}_N^d$ and $\sigma_{JH}(A)\sim\sigma_{JH}(B)$, then $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(B))$.
\end{theorem}
\begin{proof}
    For any $X \in \widetilde{\mathbb{D}}_N^d$,  there exists $ Y \in \mathbb{D}_N^d$ such that $X$ is similar to $Y$. We note that for each $i=1,2,\dots,d$,
    \begin{equation*}
        Y_iY_i^*=\Psi_{Y_i}(I)<I 
    \end{equation*}
    A standard computation then yields that $\lvert \mathrm{Tr}(Y_i)\rvert<N$ and since $X$ is similar to $Y$, $\lvert \mathrm{Tr}(X_i)\rvert<N$.
    \begin{equation*}
        \Psi_{Y_i}(I)<I \implies\Psi_{Y_j}(\Psi_{Y_i}(I))<\Psi_{Y_j}(I)<I
    \end{equation*}
    and so for any word $w$ of length k,
    \begin{equation*}
        w(Y)w(Y)^* < I.
    \end{equation*}
    As above, this gives $\lvert \mathrm{Tr}(w(Y))\rvert < N$ for every word $w$. Since $X$ is similar to $Y$, the same holds for $X$ as well. Thus we have proved that whenever $X\in \widetilde{\mathbb D}_N^d$, 
    \begin{equation}\label{ToBeUsed}
    \lvert \mathrm{Tr}(w(X))\rvert < N
    \end{equation}holds for every word $w$ of finite length.
    \\We now use the argument for the irreducible case  in Theorem \ref{Result1} to get $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(B))$ whenever A is irreducible.  
    \\A is reducible. Let $A^{ss} + U$ denote the block upper triangular representation of A, where U is a strictly upper triangular block matrix and so, there exists $D \in GL_N$ such that
     \begin{equation*}
        e^{-D}(A^{ss} +U)e^D = A.
    \end{equation*}
    Here we take $g_w : \mathbb{C} \to \mathbb{C}$ to be
    \begin{equation*}
        g_w(z)= \mathrm{Tr}(w(F(e^{-zD}(A^{ss}+zU)e^{zD}))).
    \end{equation*}
    From Lemma \ref{polydisclemma} we see that $A^{ss}+T\in\widetilde{\mathbb{D}}_N^d$ whenever $A^{ss}\in\widetilde{\mathbb{D}}_N^d$.Therefore $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(A^{ss}))$.
    Similarly, $\sigma_{JH}(F(B))\sim\sigma_{JH}(F(B^{ss}))$.
    \\$\sigma_{JH}(A) \sim \sigma_{JH}(B) \implies \sigma_{JH}(A^{ss}) \sim \sigma_{JH}(B^{ss})$ and since these are block diagonal matrices $A^{ss} \sim B^{ss}$. Following arguments for the irreducible case we get $\sigma_{JH}(F(A^{ss}))\sim\sigma_{JH}(F(B^{ss}))$.
    Therefore,
    $\sigma_{JH}(F(A))\sim\sigma_{JH}(F(B))$.
\end{proof}

\section{Cartan's theorem for spectral polyball}

We now prove Cartan's uniqueness theorem on the spectral polyball. Cartan-type theorem was proved for nc-functions by Salomon, Shalit and Shamovich.\cite{salomon2020algebras}We show that the result can be extended to all holomorphic maps on $\widetilde{\mathbb{B}}^d_N$. This requires some results of irreducible matrices and coisometries that we state here.
\begin{lemma}[Lemma 4.10,\cite{salomon2020algebras}]\label{prop2}
    Let $X\in\mathbb{M}_N^d$ be an irreducible point, such that $\rho(X)=1.$ Then X is similar to a coisometry.
\end{lemma}

\begin{lemma}[Lemma 4.11,\cite{salomon2020algebras}]\label{prop3}
    Let $g:\mathbb{D}\to\overline{\mathbb{B}_N^d}$ be an analytic function, such that g(z) is a coisometry for some $z_0\in\mathbb{D}$. Then g is constant.
\end{lemma}

\begin{lemma}[Proposition 4.14,\cite{salomon2020algebras}]\label{prop1}
    If $f:\mathbb{D}\to \widetilde{\mathbb{B}}_N^d$ is an analytic function such that f(0)=0 and f'(0) is an irreducible coisometry, then f(z) is similar to zf'(0), for every $z\in \mathbb{D}.$
\end{lemma}

With these results, we can now present a joint analogue to Cartan's Theorem \ref{1.2}. 

\begin{theorem}\label{cartan1}
    Let $G:\widetilde{\mathbb{B}}_N^d \to \widetilde{\mathbb{B}}_N^d$ be an analytic map such that G(0)=0 and $G'(0)=I$. Then: 
    \begin{enumerate}
        \item $\sigma_{JH}(G(X))\sim \sigma_{JH}(X)$ for every $X\in \widetilde{\mathbb{B}}_N^d$.
        \item $G(\lambda I)=\lambda I$ for every $\lambda \in \mathbb{B}^d_1= \{ a\in\mathbb{C}^d: \lvert a_1\rvert^2+...+\lvert a_d\rvert^2<1\}$
    \end{enumerate}
\end{theorem}
\begin{proof}
    (1) Assume that $X\in\mathbb{B}_N^d$ is an irreducible point such that $X/\lvert\lvert X\rvert\rvert$ is a coisometry. Consider the function $f:\mathbb{D}\to \widetilde{\mathbb{B}}_N^d$, defined by $f(z)=G(zX/\lvert\lvert X \rvert\rvert)$. By our assumption $f'(0)=G'(0)X/\lvert\lvert X \rvert\rvert=X/\lvert\lvert X \rvert\rvert$. Applying Lemma \ref{prop1} we have that f(z) is similar to $zX/\lvert\lvert X \rvert\rvert$.

    Now if X is an irreducible point, by Lemma \ref{4.4} and Lemma \ref{prop2}, there exists Y such that $X\sim Y$ and $Y/\lvert\lvert Y \rvert\rvert$ is a coisometry. By previous paragraph $G(Y) \sim Y$ and $G(Y)$ is irreducible. Therefore, by Theorem \ref{Result1}, $G(Y) \sim G(X)$ and $G(X) \sim X$. 

    \noindent For any arbitrary $Y \in \mathbb{B}^d$  there exists an irreducible point $X$ in $\mathbb{B}^d$ such that
    \begin{equation*}
        \lvert\lvert X\rvert\rvert < 1 -\lvert\lvert Y\rvert\rvert.
    \end{equation*}
    Then the function $h:\overline{V}=\{z\in\mathbb{C}:\lvert z-1/2\rvert\leq 1/2\}\to \mathbb M_N^d$ defined by 
    $$
    h(z) = (1-z)Y + zX
    $$ lands in  $\mathbb{B}^d$. Now fix a word $w$ and set
    $g_w:\mathbb{C}\to \mathbb{C}$ as
    \begin{equation*}
        g_w(z) = \text{Tr}(w(G(h(z))))-\text{Tr}(w(h(z))).
    \end{equation*}
    Since $X$ is irreducible and irreducible points are open, there exists an open subset $W_X$ of $\mathbb B_d$ containing $X$. Since $h(1)=X$, there is a $\delta>0$ such that whenever $z$ belongs to
    $$
    U_\delta=\{z\in V: |1-z|<\delta\},
    $$ $h(z)$ is irreducible. Since we have already proved the assertion for irreducible points, we have $\sigma(G(h(z)))\sim\sigma(h(z))$ or equivalently,
    $g(z)= 0 \ \forall \ z\in U_\delta$.
    By the Identity Theorem, 
    $g \equiv 0$. Since the word $w$ was arbitrary,
 $$
    \operatorname{Tr}(w(G(h(z)))) = \operatorname{Tr}(w(h(z)))
    $$ for all $z\in \mathbb D$. Taking $z=0$ and applying Theorem \ref{problemlemma} we get $\sigma_{JH}(G(Y))\sim\sigma_{JH}(Y)$ as required.
    
    Finally, if $Y\in \widetilde{\mathbb{B}}^d$, then there exists $Y' \in \mathbb{B}^d$ such that $Y'\sim Y$ and by Theorem \ref{Result1},
    \\$\sigma_{JH}(G(Y))\sim\sigma_{JH}(Y)$.
    \\\\(2) For any non-zero $\lambda\in\mathbb{B}^d_1$, we can define $\mu $ such that, $\mu=\frac{\lambda}{\lvert\lambda\rvert}\in\partial\mathbb{B}^d_1$. Consider the function $g:\mathbb{D}\to \overline{\mathbb{B}^d_N}$, defined by $g(z)=G(z\mu I)/z.$ By our assumption $g(0)=G'(0)\mu I=\mu I$.
    By Lemma \ref{prop3} $g$ is a constant function. Therefore, $G(z\mu I)=z\mu I$ and in particular, putting $z=\lvert\lambda\rvert$ we get $G(\lambda I)=\lambda I$.
\end{proof}

\section*{Acknowledgements}
%
 I would like to thank my thesis supervisor, Dr. Haripada Sau, for suggesting the problem and many fruitful discussions that led to this manuscript. The author gratefully acknowledges the Department of Science and Technology (DST), Government of India, for financial support through the Kishore Vaigyanik Protsahan Yojana (KVPY) fellowship (Registration No. X026010011).

\section*{AI Disclosure}
The author declares the use of Gemini 3.1 Pro in formalizing the module structure constructed in Theorem \ref{problemlemma}. Gemini 3.1 Pro has also been used to find references to relevant material. All the edits were reviewed and verified by the author, who accepts full responsibility for the final text.
\printbibliography

\end{document}